\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.5in,textheight=9.04in,centering,headheight=15pt,headsep=18pt,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,xcolor}
\definecolor{ink}{RGB}{24,50,86}
\definecolor{accent}{RGB}{0,95,85}
\usepackage[unicode,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1,
colorlinks,linkcolor=ink,citecolor=accent,urlcolor=accent,
pdfauthor={Ruiqing Yan, Ting Gan},pdftitle={Quantum capacity of platypus channels with qutrit environments}]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\proj}[1]{|#1\rangle\langle #1|}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\cN}{\mathcal N}

\allowdisplaybreaks[2]
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\un}{\mathrm{u}}

\newcommand{\oneq}{Q^{(1)}}
\newcommand{\PL}{\mathcal O}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Quantum capacity of platypus channels\\[.22em]
with qutrit environments\par}
\vspace{.85em}
{\large Ruiqing Yan \qquad Ting Gan\par}
 \vspace{.22em}
 {\small School of Computer Science, Wuhan University\par}
\end{center}

\begin{abstract}
For the platypus channel $\mathcal M_4$ with a flat qutrit
environment we obtain $Q=\log_2 C=0.5514630897\ldots$
qubits per use, where $C^2(C-1)=1$. We prove additivity
of optimized coherent information for every finite product
of platypus channels with environment dimensions at most
three, with arbitrary reset spectra. The capacity of an
ordinary factor depends only on the largest reset eigenvalue $1/D$
and equals $\log_2 C_D$ with $C_D^{D-1}(C_D-1)=1$.
We characterize all maximizing joint inputs. For arbitrary inputs,
we bound the loss in coherent information from below by a sharp
relative-entropy penalty on the branch-label distribution.

The proof measures a single active site with independent
random phases in a marginal eigenbasis. A comparison of truncated resolvents gives a
nonnegative function whose integral controls the entropy
at every posterior activity. A separate qutrit estimate
bounds the classical information revealed by the record.
Two finite inequalities are certified by integer and
rational interval calculations. The result requires no
assumption of spin alignment.
\end{abstract}

\section{The channel and the result}\label{sec:intro}

A platypus channel has two branches. On the inactive branch the receiver and
environment share a fixed purification of the reset state.
The receiver also retains the inactive register. An active input is sent to the
environment, with the receiver seeing a flag. Joint
encodings can correlate the branch labels and entangle
the systems sent to the environment across uses. We
show that neither operation can improve the optimal
rate when each environment has dimension at most three.

More precisely, let $\tau=\sum_{j=1}^d\lambda_j[j]$ on
$\C^d$, with $[v]=vv^\dagger$. We allow zero eigenvalues.
Let $\ell$ be a positive integer. Define
$\PL_\tau^{[\ell]}$ by tracing out $E$ in the isometry
from $\C^\ell\oplus\C^d$ given by
\begin{align*}
 V\ket{0,r}&=\sum_{j=1}^d\sqrt{\lambda_j}\ket{r,j}_B\ket j_E
                                    && (1\le r\le\ell),\\
 V\ket{1,j}&=\ket{*}_B\ket j_E       && (1\le j\le d).
\end{align*}
The ordinary channel $\PL_\tau$ has $\ell=1$. The extension
carries an $\ell$-dimensional register to the receiver on
inactivity. The flat case $\PL_{I_d/d}$ is $\mathcal M_{d+1}$
in the notation of \cite{LLSSS,LLSSS2}.

All spaces are finite dimensional. From here on we use
natural logarithms and rates in nats. Write
\[
 I_c(\zeta,\cN)=S(\cN(\zeta))-S(\cN^c(\zeta)),\qquad
 \oneq(\cN)=\max_\zeta I_c(\zeta,\cN),\qquad
 Q(\cN)=\lim_{N\to\infty}\frac{\oneq(\cN^{\otimes N})}{N},
\]
using the quantum coding theorem \cite{Dev}.

\begin{theorem}\label{th:main}
Let $\cN=\bigotimes_{i=1}^n\PL_{\tau_i}^{[\ell_i]}$
with $d_i\le3$ for each factor. Put
$D_i=1/\|\tau_i\|_\infty$ and let $C_i>1$ be the unique
solution of
\[
                      C_i^{D_i-1}(C_i-1)=\ell_i^{D_i}.
\]
Then
\[
 \oneq(\cN)=Q(\cN)=\sum_i\log C_i .
\]
With $x_i=(C_i-1)^{-1}$ and $a_i=x_i/(D_i+x_i)$, all
maximizing inputs for $\oneq(\cN)$ are exactly
\[
 \bigotimes_i\left[(1-a_i)\frac{I_{\ell_i}}{\ell_i}
                     \oplus a_i[u_i]\right],\qquad
 \tau_i u_i=D_i^{-1}u_i,\quad \|u_i\|=1 .
\]
This classification is for the original input, including
possible coherences between branches.
\end{theorem}

\paragraph{Relation to earlier results.}
Leditzky, Leung, Siddhu, Smith and Smolin calculated the
one-use value for the original family and related the
capacity problem to spin alignment \cite{LLSSS,LLSSS2}.
For the flat case their conditional formula appears in
\cite[Eq.~(59)]{LLSSS2}. The transposition bound gives
$\log(1+1/\sqrt d)$ \cite[Theorem~4]{LLSSS}, and
\cite[Theorem~1]{WZM} gives the analogous upper bound
$\log(1+1/\sqrt D)$ for general spectra. Tripodo
\cite{Tri} establishes exact additivity for products with
qubit environments. For a single $\mathcal M_4$ alongside
any number of those factors, Theorem~9.1 there bounds
the excess by less than $0.002$ bits. Theorem~\ref{th:main}
eliminates this excess and allows arbitrarily many qutrit
environments with unrelated spectra. In particular, it applies to
every tensor power of $\mathcal M_4$ and hence determines its
regularized quantum capacity.

The fixed-mask entropy problem and its stronger
majorization variants are studied in \cite{AK,Al,SC}.
Our entropy bound is sharp at selected product laws and
charges correlations between the labels. It does not
settle von Neumann spin alignment for arbitrary prescribed
mask laws. Likewise the channel theorem is restricted to
the indicated products. Erasure partners can give genuine
superadditivity in this family \cite{LLSSS2,WZM}.

\paragraph{How to read the proof.}
Section~\ref{sec:masks} gives the entropy inequality and
the induction that reduces it to one local statement.
Section~\ref{sec:frommask} deduces the channel theorem.
The remaining sections prove the local statement.
Section~\ref{sec:phasequantum} bounds the quantum
information of a phase measurement from below in every
dimension. Section~\ref{sec:phaseclassical} bounds the
classical information from above in dimension three.
Section~\ref{sec:phasecomparison} compares two spectral
laws in arbitrary dimension. Section~\ref{sec:allposterior}
combines the estimates for every posterior probability.

\section{Masks and the entropy inequality}\label{sec:masks}

For a finite list of systems $A_i=\C^{d_i}$ and states
$\tau_i$, let $X=(X_1,\ldots,X_n)$ be a random bit string
with law $m$. The set of sites with $X_i=1$ is called
the active set. For every occupied mask $z$ choose an
arbitrary state $\omega_z$ on its active sites. In tensor
products the original order of the sites is understood. Put
\[
 t_i=\Pr(X_i=1),\qquad
 \Omega=\sum_z m(z)\,\omega_z\otimes\bigotimes_{i:z_i=0}\tau_i,
 \qquad
 F=H(m)+\sum_i(1-t_i)S(\tau_i)-S(\Omega).
\]
The empty set carries the unique scalar state.
For $u,v\ge0$ write
\[
 b(u,v)=(u+v)\log(u+v)-u\log u-v\log v,\qquad
 h(t)=b(1-t,t).
\]
A one-site pure top eigenvector on activity gives
$j_D(t)=b((1-t)/D,t)$, where $D=1/\|\tau\|_\infty$.
For any $x>0$ define
\begin{align*}
 a_{D,x}&=\frac{x}{D+x},&
 \gamma_{D,x}&=\frac{\log(1+1/x)}{\log(1+D/x)},\\
 T_{D,x}(t)&=t\log(1+1/x)+(1-t)D^{-1}\log(1+x),&
 b_{D,x}&=\frac{\log(1+x)}D-\gamma_{D,x}\log(1+x/D).
\end{align*}
Thus $T_{D,x}$ is the tangent to $j_D$ at $a_{D,x}$.
The binary relative entropy is
$D_2(t\Vert a)=t\log(t/a)+(1-t)\log((1-t)/(1-a))$.

\begin{theorem}[Sharp entropy bound]\label{th:mask}
Suppose $d_i\le3$ and $0<x_i\le43/20$ at every site.
Attach indices $i$ to the above parameters with
$D_i=1/\|\tau_i\|_\infty$, and order the sites by
$\gamma_1\le\cdots\le\gamma_n$. With
$p_i=\Pr(X_i=1\mid X_{<i})$, one has
\begin{align}
 F&\le \sum_i[T_i(t_i)-\gamma_i\E D_2(p_i\Vert a_i)]
                                      \label{eq:maskbound}\\
 &=\sum_i[\gamma_i H(X_i\mid X_{<i})+b_i(1-t_i)].
                                      \nonumber
\end{align}
Each coefficient of the relative entropy is individually
optimal. Equality holds precisely as follows, on masks of
positive probability.
\begin{enumerate}
\item Sites which are always active carry a common pure
state, possibly entangled across these sites.
\item On all other sites with $D_i>1$, the mask has the
product law of probabilities $a_i$. On the remaining
sites with $D_i=1$ its conditional law is arbitrary.
\item Outside the always active set, each active site
carries a fixed unit top eigenvector of $\tau_i$, in
product with the other factors.
\end{enumerate}
\end{theorem}

For example, take independent masks with probabilities
$a_i=x_i/(D_i+x_i)$. The minimum of $S(\Omega)$ is attained
by aligned factors and equals
\[
 \sum_i S((1-a_i)\tau_i+a_i[u_i]),
 \qquad \tau_i u_i=D_i^{-1}u_i,\quad \|u_i\|=1 .
\]
For $D_i=3$ the range includes $a_i\le43/103$. The
restriction on the reference probabilities is important.
Nothing in \eqref{eq:maskbound} restricts the actual
conditional probabilities $p_i$.

\subsection{The local step}

At one site $A$ let $\rho$ be an inactive-branch state
on the remaining system $B$. The active branch has a
state $\sigma=\sum_z p_z\sigma_z$ on $AB$, with an
arbitrary classical label $Z$. Write
$\nu=\tr_B\sigma$ and $\beta=\tr_A\sigma$.
For $0\le t\le1$ put
\begin{align*}
 g&=S((1-t)\tau\otimes\rho+t\sigma)
                           -(1-t)S(\rho)-tS(\beta),\\
 H(t)&=S((1-t)\tau+t[u]),\qquad
              \tau u=D^{-1}u,\quad\|u\|=1.
\end{align*}
In particular $h(t)+(1-t)S(\tau)-H(t)=j_D(t)$.
A measurement on $A$ in the active branch gives a
record $Y$. In that branch let $J=I(Y:B)$ and $I=I(Y:Z)$,
with the usual classical--quantum mutual information.
Write $S_{\un}(M)=-\tr M\log M$ also for unnormalized
positive matrices.

\begin{lemma}[Removal of a site]\label{lem:removal}
For $d=\dim A\le3$, $0<x\le43/20$ and any finite $B$,
there is a record such that
\begin{equation}\label{eq:removal}
 h(t)+(1-t)S(\tau)-g-t[J-(1-\gamma_{D,x})I]
       \le \gamma_{D,x}h(t)+b_{D,x}(1-t).
\end{equation}
If $D>1$ and $t<1$, equality for the chosen record requires
$t=a_{D,x}$, $\rho=\beta$, $\nu$ a pure
top eigenstate of $\tau$, and a deterministic record.
\end{lemma}

The proof for $0<t<1$ occupies
Sections~\ref{sec:phasequantum}--\ref{sec:allposterior}.
At $t=0$ the inequality is $0\le b_{D,x}$, strict for
$D>1$ by the scalar remainder in Section~\ref{sec:allposterior}.
At $t=1$ use any rank-one basis measurement. Purify
$\sigma$ on $R$. Then $J+S(\sigma)-S(\beta)=I(Y:R)\ge I$,
because conditional on $Y$ the state on $BR$ is pure and
the ensemble label can be generated by measuring $R$.
Thus the left side is at most $-\gamma_{D,x}I$.
For a missing branch its conditional states can be assigned
arbitrarily since their weights vanish.

\subsection{Iteration and equality}

\begin{proof}[Proof of Theorem~\ref{th:mask} from Lemma~\ref{lem:removal}]
The two expressions on the right of \eqref{eq:maskbound}
agree by expanding the divergences. Use induction on the
number of sites, starting from the empty list. At the first
site let $Z=X_{>1}$ and use the record of the lemma when
$X_1=1$, and a constant record when $X_1=0$. The remaining
states conditioned on $X_1,Y$ have the same mask form,
since the measurement does not change any inactive reset.
Write $F_-$ for the conditional objective on those sites.
The entropy chain rule gives
\[
 F=\E F_-+h(t)+(1-t)S(\tau)-g+t(I-J).
\]
The induction bound on $\E F_-$ is the suffix sum in
\eqref{eq:maskbound} in its conditional entropy form, less
\[
 \sum_{i>1}\gamma_i I(X_i:Y\mid X_{<i})
 \ge \gamma_1 I(Z:Y\mid X_1)=\gamma_1tI .
\]
This is precisely the cost in \eqref{eq:removal}.
The record can be continuous, with expectations taken
over conditional states. Equivalently one can preserve
the POVM normalization and the two information quantities
by a finite convex combination, as explained below.
This proves the inequality.

We use the same induction for the equality statement.
At each length first treat pure active states. For shorter
lists the full assertion, including mixed states, is available.
If all resets are pure, the bound is $H(m)-S(\Omega)\le H(m)$.
Equality means that every occupied output is the same
pure state. Each site which is sometimes inactive must
then be a pure reset factor. This is exactly the claim.

Let $K$ be the set of always active sites. If it is
nonempty, measure all of $K$ in any joint orthonormal
basis and use the already proved bound on the remaining
sites for every outcome. A deterministic mask bit has
zero entropy and can be omitted from every conditioning
string. Write $Z$ for the remaining mask and $Y$ for the outcome.
As at $t=1$, the gain in $F$ over the average remaining objective is
$I(Y:Z)-I(Y:R)\le0$, where $R$ purifies $\Omega$ before measurement.
The conditional entropy bound loses a further
$\sum_{i\notin K}\gamma_i I(X_i:Y\mid X_{<i})$, at least the
smallest remaining $\gamma_i$ times $I(Y:Z)$ when sites remain.
If all sites are
in $K$, equality simply means that the joint state is
pure. Otherwise equality requires independence for every
basis measurement, hence a common marginal on $K$ for
all occupied masks. The conditional problems all have
the original remaining law and attain equality.
By induction this law is the asserted one and every
pure reset outside $K$ is a fixed factor, also before
conditioning. There is an occupied mask in which all
mixed resets outside $K$ are inactive. For this mask the pure active
state shows that the common marginal on $K$ is pure. It
factors out of every mask and induction finishes the
case $K\ne\varnothing$.

Now suppose there are no always active sites and some
reset is mixed. By ordering, $D_1>1$. Equality in the
local step forces $t=a_{D_1,x_1}$ and permits a constant
record. Both conditional suffix problems attain equality,
and their average states are identical, $\rho=\beta$.
Every active mask factors at the first site since
its average marginal there is pure.

The two conditional forced sets are disjoint. If a site
is forced in one branch, the common marginal on the entire
forced set of that branch is pure. In the other branch
this marginal is a product of the one-site averages on
nonforced sites. Each such average with $D_i>1$ is mixed.
Thus a conditional forced set contains only pure resets,
and its factors are their prescribed pure states. Both
branches now have the same reference product law on the
mixed resets of the suffix, and the same top vectors
there, determined by the one-site averages. This proves
the assertion for pure active states.

For arbitrary active states refine independently on
each occupied mask. Concavity of the output entropy
implies that equality forces every pure realization
of positive weight to attain equality, with the same
output by strict concavity. The marginal on $K$ and
the single-site output marginals elsewhere determine
all its factors. This proves necessity in full generality.
Conversely the stated families attain equality by direct
substitution, since the pure reset sites come last.
Finally force just one site to be active and use the
reference product law everywhere else, with aligned
states. The single nonzero divergence is then
$\log(1/a_i)$ and equality holds. This proves individual
optimality.
\end{proof}

\section{From the entropy bound to capacity}\label{sec:frommask}

Consider a product input space with an arbitrary joint
state $\zeta$. Pinch by the active and inactive subspaces
at each site, obtaining the mask law $m$. The receiver
subspaces for the two branches are orthogonal, so this
operation leaves the complementary output unchanged
and pinches the receiver output. Consequently coherent
information can only increase. Conditional on a mask $z$,
the environment receives the marginal $\omega_z$ of the
active inputs tensored with the inactive resets. The
receiver obtains the marginal of the inactive registers,
a copy of each inactive reset in its eigenbasis, and
the star letters. In particular
\begin{equation}\label{eq:precap}
 I_c(\zeta)\le F+\sum_i(1-t_i)\log\ell_i .
\end{equation}
The maximization over inactive registers is exact for each
mask, by choosing them maximally mixed and independent of
the active inputs.

For one site the aligned coherent information at activity
$t$ is $j_D(t)+(1-t)\log\ell$. Its derivative is
\[
 \log(1+1/x)-D^{-1}\log(1+x)-\log\ell,\qquad
 x=\frac{Dt}{1-t}.
\]
This expression decreases strictly from $+\infty$ to
$-\infty$, so there is a unique maximizing ratio $x$.
The ratio increases with $D$ and decreases with $\ell$.
For $D=3,\ell=1$ it solves $x^3=(1+x)^2$ and is
strictly less than $43/20$. Thus all these maximizing
ratios lie in the range of Theorem~\ref{th:mask}.
At such a ratio the tangent
$T_{D,x}(t)+(1-t)\log\ell$ is constant in $t$, equal
to $\log C$ with $C=1+1/x$. The zero-derivative equation
is precisely
\[
                         C^{D-1}(C-1)=\ell^D .
\]
Together \eqref{eq:maskbound} and \eqref{eq:precap} yield
the quantitative bound
\begin{equation}\label{eq:deficit}
 \sum_i\log C_i-I_c(\zeta)
 \ \ge\ \sum_i\gamma_i\E D_2(p_i\Vert a_i)
 \ \ge\ \min_i\gamma_i\,
      D_{\rm KL}\left(m\,\middle\Vert\,
                      \bigotimes_i\mathrm{Bern}(a_i)\right).
\end{equation}
Here and below the sites are in the order of
Theorem~\ref{th:mask}. In particular any input attaining
the optimum has the indicated product mask law, of full
support. Equality in the mask theorem forces a fixed pure
top factor on each active site. The inactive registers
must be jointly maximally mixed for each mask by equality
in \eqref{eq:precap}. They factor from the active registers
by purity. The pinched state is therefore exactly the
product in Theorem~\ref{th:main}.

Finally the pre-pinching state is supported on the tensor
product of the inactive spaces plus the respective active
lines, by positivity. The channel on this restricted space
maps an inactive block $L$ to $L\otimes\tau$, the active
diagonal to the star block, and an inactive-to-active
column $v$ to the column $v\otimes\sqrt\tau\,\overline u$
in the reset eigenbasis. The last vector factor is nonzero.
The map is injective on this space and so is its tensor
product. Equality in the entropy increase under receiver
pinching forces the receiver output to agree with its
pinching, by strict concavity applied to the averaging
unitaries. Injectivity now proves that the original input
already equals the stated product. These inputs attain the
bound directly. Applying the same argument to every tensor
power proves Theorem~\ref{th:main} by the quantum coding
theorem.

\paragraph{A stability consequence.}
For an input within $\epsilon$ nats of the product optimum,
the total variation distance between its mask law and the
optimal one is at most $\sqrt{\epsilon/(2\min_i\gamma_i)}$
by Pinsker's inequality. The sharper first bound in
\eqref{eq:deficit} has the best possible coefficient on
each site. In the one-forced-site examples of
Theorem~\ref{th:mask}, choose the inactive registers
maximally mixed. Then both \eqref{eq:precap} and the
first inequality of \eqref{eq:deficit} are equalities.

\section{A phase measurement and its quantum information}
\label{sec:phasequantum}

Let $A=\C^d$ with $d\ge2$ and let $B$ be an arbitrary finite-dimensional
system. Consider an ensemble
\[
 \sigma=\sum_z p_z\sigma_z,\qquad
 \nu=\tr_B\sigma,\qquad \beta=\tr_A\sigma,
\]
where the states $\sigma_z$ on $AB$ may be mixed.
Write $\nu_z=\tr_B\sigma_z$.
All logarithms are natural.

For a positive definite matrix $C$ and an arbitrary complex
matrix $X$ of the same size, put
\[
 \|X\|_C^2=\tr X^\dagger\mathcal L_C(X),\qquad
 \mathcal L_C(X)=\int_0^\infty
        (C+sI)^{-1}X(C+sI)^{-1}\,ds.
\]
For singular reference matrices we restrict to their supports.
This form is jointly convex. Indeed, let $L_C,R_C$ be left and
right multiplication by $C$ on Hilbert--Schmidt space.
Diagonalization gives
\[
 \|X\|_C^2=\int_0^1
 \langle X,(tL_C+(1-t)R_C)^{-1}X\rangle\,dt .
\]
The integrand is a supremum of affine functions, by completing
the square. The same conclusion for supported pairs follows
by adding $\epsilon I$ to $C$ and passing to the limit.

Choose an orthonormal eigenbasis of $\nu$ and write
$\sigma=(\sigma_{ij})_{i,j=1}^d$ in this basis. Throughout
the proof we use the quantities
\begin{equation}\label{eq:phaseVW}
 V=\sum_{i\ne j}\|\sigma_{ij}\|_\beta^2,\qquad
 W=1-\sum_i\|\sigma_{ii}\|_\beta^2.
\end{equation}
Both quantities are nonnegative. Indeed, $\sigma_{ii}\le\beta$
and the positivity of $\mathcal L_\beta$ give
$\mathcal L_\beta(\sigma_{ii})\le I$ on $\supp\beta$.

Let $\theta_1,\ldots,\theta_d$ be independent uniform
phases and let
\[
 e=(e^{\mathrm i\theta_1},\ldots,e^{\mathrm i\theta_d})^{\mathsf T}.
\]
Use the rank-one measurement with effect density $\proj e$
relative to the normalized phase measure. Since
$\E\proj e=I$ and $e^\dagger\nu e=1$ pointwise, its outcome
law is the original phase measure. The conditional state
on $B$ is
\[
 T_e=(\bra e\otimes I)\sigma(\ket e\otimes I),
 \qquad \E T_e=\beta.
\]
Write $Y$ for the outcome and $Z$ for the ensemble label.
The two mutual informations are
\begin{align}
 J&=I(Y:B)=S(\beta)-\E S(T_e),\label{eq:phaseJ}\\
 I&=I(Y:Z)=\sum_zp_z\E m_z\log m_z,\qquad
 m_z=e^\dagger\nu_z e.                         \label{eq:phaseI}
\end{align}
The convention at zero is $0\log0=0$.
In particular, there is no correction from a nonconstant
average outcome density. The record may be made finite.
Apply the finite-dimensional convex hull theorem to the
continuous list $\proj e$, $S(T_e)$ and
$\sum_zp_zm_z\log m_z$ on the compact phase torus.
A finite convex combination preserves their means, hence
normalization and both $J$ and $I$. We work with the
continuous version in the proof.

\begin{theorem}\label{th:phasequantum}
Write $q=d-1$. The phase measurement satisfies
\[
 J\ge c_dV,\qquad
 c_d=\min_{0\le t\le1}\frac{\log(1+qt)}{qt(2-t)}
\]
with the continuous value at zero. In particular
$c_2=1/2$ and $c_3\ge.45915$.
\end{theorem}

\subsection{A comparison for matrices with zero sum}

\begin{lemma}\label{lem:phasemajor}
Let $X_1,\ldots,X_d$ be Hermitian matrices with sum zero.
Collect their positive eigenvalues in decreasing order in $p$
and the absolute values of their negative eigenvalues in
decreasing order in $n$. Then
\[
 (\underbrace{p_1/q,\ldots,p_1/q}_{q},
  \underbrace{p_2/q,\ldots,p_2/q}_{q},\ldots)\prec_w n .
\]
Lists are padded with zeros. Here $\prec_w$ means that every
initial partial sum on the left is at most the one on the right.
\end{lemma}
\begin{proof}
For the first $k$ positive eigenvalues, let $P$ project onto
the span of their eigenvectors, chosen orthonormally within
each matrix. If $k_i$ come from $X_i$, the rank of
$P(X_i)_-P$ is at most $\rank P-k_i$. The total rank of
these compressions is at most $d\rank P-k\le qk$. Hence
\[
 \sum_{j\le k}p_j\le\sum_i\tr P(X_i)_+P
 =\sum_i\tr P(X_i)_-P\le\sum_{j\le qk}n_j.
\]
The last step follows from the variational principle for
eigenvalue sums applied to the direct sum. The partial sums
on the right are concave in the integer index, which fills
in the intermediate comparisons.
\end{proof}

\subsection{A correction to the logarithm}

Put $c=c_d$ and $F(x)=x-\log(1+x)-cx^2$ for $x>-1$.
We construct a bounded $C^1$ function $H$ which vanishes on
the negative half-line, is $O(x^2)$ at the origin, and
satisfies $H'\ge0$ and
\begin{equation}\label{eq:phasepair}
 F(qt)+qF(-t)+H(qt)-(1-t)qtH'(qt)\ge0
                       \quad(0\le t<1).
\end{equation}
For $q=1$, $\log(1+t)\ge t-t^2/2$ gives $c=1/2$.
Use $H=0$ and $-\log(1-t^2)\ge t^2$.

For $q>1$, the ratio defining $c$ decreases just to the
right of zero and increases just to the left of one.
Thus $c<1/2$ and it has an interior minimizer $t_*$. Write
\[
 P(t)=F(qt)+qF(-t),\qquad
 B(t)=\log(1+qt)-cq\,t(2-t).
\]
Then $B\ge0$ and $B(t_*)=B'(t_*)=0$. The sign of $B'$ is
that of the quadratic $1-2c(1+qt)(1-t)$, so $t_*$ is its
larger root. In particular,
\[
 P'(t)=q(q+1)t\left[\frac1{(1+qt)(1-t)}-2c\right]
 \ge0\qquad (t_*\le t<1).
\]
For $0\le t\le t_*$ define
\[
 h(t)=\frac{(1+qt)\log(1+qt)+q(1-t)\log(1-t)
                  -cq(q+1)t^2}{1-t}.
\]
Direct differentiation gives
\[
 h'(t)=\frac{q+1}{(1-t)^2}B(t),\qquad
 P(t)+h(t)-t(1-t)h'(t)=0.
\]
Set $H(qt)=h(\min\{t,t_*\})$ for $t\ge0$ and $H=0$ on
negative arguments. Both joining derivatives vanish.
The identity proves \eqref{eq:phasepair} up to $t_*$,
and monotonicity of $P$ proves it thereafter.

For the numerical lower bound at $q=2$, take $c=.45915$
in $B$. Its only possible interior minimum is in
$(.38,.39)$, as seen from the quadratic for $B'$.
There $B$ is convex. At $t_1=1537/4000$, rational arithmetic
gives $|B'(t_1)|<.000016$ and $B(t_1)>.00000324$, using
\[
 \log(1+2t_1)>2\sum_{j=0}^4
                  \frac{(t_1/(1+t_1))^{2j+1}}{2j+1}.
\]
The tangent at $t_1$ is positive throughout the interval.
Since $B(0)=0$, this proves the asserted bound on $c_3$.

\subsection{Integration over the resolvent parameter}

\begin{proof}[Proof of Theorem~\ref{th:phasequantum}]
Work on the support of $\beta$. For each outcome define
\[
 R_s=(\beta+sI)^{-1},\qquad
 X_e(s)=R_s^{1/2}(T_e-\beta)R_s^{1/2}.
\]
The trace log-determinant representation of the entropy
difference gives
\begin{equation}\label{eq:phaselogdet}
 J=\int_0^\infty
     \E\tr\big[X_e(s)-\log(I+X_e(s))\big]\,ds.
\end{equation}
Indeed $\tr\log(I+X_e)=\log\det(T_e+sI)
-\log\det(\beta+sI)$ and $\E X_e=0$. Integrating up to
a cutoff and using the primitive $z\log z-z$ proves the
identity, since the traces of $T_e$ and $\beta$ agree.
The integrand is nonnegative.

Phase orthogonality gives
\begin{equation}\label{eq:phaseorth}
 \int_0^\infty\E\tr X_e(s)^2\,ds
 =\sum_{i\ne j}\int_0^\infty
        \tr\sigma_{ij}^\dagger R_s\sigma_{ij}R_s\,ds
 =V.
\end{equation}

For fixed $s$ group the phase outcomes into orbits
$e^{(k)}_j=\exp(2\pi\mathrm i kj/d)e_j$, $0\le k<d$.
The conditional states sum to $d\beta$. The corresponding
$X$ matrices therefore sum to zero and satisfy
\[
 -I\prec X\preceq q(I-sR_s)\prec qI.
\]
Suppressing the outcome index, $X'=-\tfrac12(R_sX+XR_s)$.
Differentiating $s\tr H(X(s))$ gives
\[
 \frac{d}{ds}\big[s\tr H(X)\big]
 =\tr[H(X)-sR_sXH'(X)]
 \ge\tr[H(X)-(I-X/q)XH'(X)] .
\]
Only $XH'(X)\succeq0$ and $sR_s\preceq I-X/q$ are needed
for the trace inequality. Both boundary terms vanish, since
$H$ is bounded and $X=O(s^{-1})$ at infinity.

Now $l(t)=F(-t)$ is increasing and convex on $[0,1)$,
because $l(0)=l'(0)=0$ and $l''(t)=(1-t)^{-2}-2c\ge0$.
Thus Lemma~\ref{lem:phasemajor} gives
$\sum_j l(n_j)\ge q\sum_j l(p_j/q)$, by the positive-part
representation of convex functions. The sum of $\tr F(X)$
and the displayed derivatives over an orbit is at least
\[
 \sum_j\left[F(p_j)+H(p_j)-(1-p_j/q)p_jH'(p_j)
                         +qF(-p_j/q)\right]\ge0
\]
by \eqref{eq:phasepair}. Average over the orbits and
integrate first on a compact positive interval, then let
its endpoints tend to zero and infinity. The boundary
terms vanish uniformly. Equations
\eqref{eq:phaselogdet} and \eqref{eq:phaseorth} now
give $J-cV\ge0$.
\end{proof}

\section{The classical information of the phase measurement}
\label{sec:phaseclassical}

We retain the measurement, basis and notation
\eqref{eq:phaseVW}--\eqref{eq:phaseI}.
The next estimate uses the actual conditional active states.
In particular, its right side may vanish for a highly
nonuniform active marginal.

\begin{theorem}\label{th:phaseclassical}
For every finite ensemble on $\C^3\otimes B$,
\begin{equation}\label{eq:phaseleak}
                         I\le\frac34 W.
\end{equation}
The coefficient $3/4$ is optimal.
\end{theorem}

\subsection{Reduction to a single qutrit state}

The joint convexity of the BKM quadratic form implies that
$W$ is concave in $\sigma$ when the measurement basis is
held fixed. Refining a classical ensemble label cannot
decrease the mutual information with the outcome.
We may therefore refine every $\sigma_z$ into pure states
and bound the leakage of each refined label separately.
The basis throughout this argument remains the original
eigenbasis of $\nu$.

Let $\rho$ be an arbitrary qutrit state in this fixed basis.
Define $W_{\rm p}(\rho)$ by evaluating $W$ on any purification
of $\rho$. It is independent of the choice of purification.
It suffices to prove
\begin{equation}\label{eq:phasepuretarget}
 \mathcal I(\rho):=\E(e^\dagger\rho e)\log(e^\dagger\rho e)
                         \le\frac34 W_{\rm p}(\rho).
\end{equation}

Write
\[
 a=|\rho_{12}|,\qquad b=|\rho_{23}|,\qquad c=|\rho_{31}|,
 \qquad u=\Re(\rho_{12}\rho_{23}\rho_{31}),
\]
and put
\[
 s=a^2+b^2+c^2,\qquad
 B_0=a^2b^2+b^2c^2+c^2a^2.
\]
These letters denote local scalar variables in this section.
We may permute the coordinates so that $a\ge b\ge c$.
If $s=0$, then $e^\dagger\rho e=1$ pointwise, and the
assertion follows immediately. Henceforth assume $s>0$.

\subsection{A spectral lower bound for the purification deficit}

Let $\rho=U\operatorname{diag}(\lambda_1,\lambda_2,\lambda_3)
U^\dagger$ and write
\[
 C_{jk}=\sum_i|U_{ij}|^2|U_{ik}|^2.
\]
By the Schmidt decomposition,
\begin{equation}\label{eq:phasepurformula}
 W_{\rm p}(\rho)=\sum_{j,k}C_{jk}
 \left[
 \frac{\lambda_j+\lambda_k}{2}-
 \frac{\lambda_j\lambda_k(\log\lambda_j-\log\lambda_k)}
      {\lambda_j-\lambda_k}
 \right].
\end{equation}
The entire term containing the divided difference,
including the factor $\lambda_j\lambda_k$, is extended
continuously to the diagonal and to zero eigenvalues.
To see the formula, choose the
purification with Schmidt coefficients $\sqrt{\lambda_j}$.
The diagonal block of the purified state at coordinate $i$
has matrix entries
$\sqrt{\lambda_j\lambda_k}U_{ij}\overline{U_{ik}}$
in a suitable basis of the purifying system.
Apply the logarithmic derivative in that basis and sum
over $i$.

Define
\[
 R=4s-\frac{3B_0}{s},\qquad
 L=3\big(\max\{B_0,abc\}-u\big).
\]
We claim that
\begin{equation}\label{eq:phasepurlower}
 \frac34W_{\rm p}(\rho)\ge
 s+L+\frac{L^2}{s}
 +s\left(\frac R5+\frac{3R^2}{35}+\frac{R^3}{21}\right).
\end{equation}

For the proof, give the ordered pairs $(j,k)$ the
probability weights
\[
             \frac{C_{jk}(\lambda_j-\lambda_k)^2}{4s}.
\]
They sum to one, since
\[
 \sum_{j,k}C_{jk}(\lambda_j-\lambda_k)^2
 =2\left(\tr\rho^2-\sum_i\rho_{ii}^2\right)=4s.
\]
Only distinct indices occur with positive probability.
Let $l$ denote the third index and set
\[
 z=\lambda_l,\qquad v=(\lambda_j-\lambda_k)^2.
\]
We use the identities
\begin{align}
 \E z&=\frac{a^2\rho_{33}+b^2\rho_{11}+c^2\rho_{22}-3u}{s},
                                                   \label{eq:phasezmoment}\\
 \E v&=4s-\frac{3B_0}{s}
 +\frac{a^2(\rho_{11}-\rho_{22})^2
       +b^2(\rho_{22}-\rho_{33})^2
       +c^2(\rho_{33}-\rho_{11})^2}{s}.
                                                   \label{eq:phasevmoment}
\end{align}
Here and below the expectation in spectral identities is
over the ordered pairs.

For clarity, let $P_i=\proj i$, let
$A_i=[\rho,P_i]$ and $B_i=[\rho,A_i]$.
In the eigenbasis of $\rho$,
\[
 4s(1-\E z)=2\sum_i\tr\rho A_i^\dagger A_i,\qquad
 4s\E v=\sum_i\tr B_i^2.
\]
In the original basis the first expression equals
\[
 4\sum_{i<j}|\rho_{ij}|^2(\rho_{ii}+\rho_{jj})+12u.
\]
To compute the second, put $r_i=\sum_{j\ne i}|\rho_{ij}|^2$.
The diagonal entries of $B_i$ are $2r_i$ at $i$ and
$-2|\rho_{ij}|^2$ at $j\ne i$.
The off-diagonal entries in row $i$ are
\[
 (B_i)_{ij}=(\rho_{jj}-\rho_{ii})\rho_{ij}
                           +\rho_{ik}\rho_{kj},
 \qquad \{i,j,k\}=\{1,2,3\}.
\]
The remaining off-diagonal entries are
$-2\rho_{ji}\rho_{ik}$. In the sum over $i$ the mixed
terms cancel in pairs. This gives
\[
 \sum_i\tr B_i^2
 =16(a^4+b^4+c^4)+20B_0
   +4\sum_{i<j}|\rho_{ij}|^2(\rho_{ii}-\rho_{jj})^2,
\]
which proves both identities.

We next show
\begin{equation}\label{eq:phasepsd}
 a^2\rho_{33}+b^2\rho_{11}+c^2\rho_{22}
                         \ge3\max\{B_0,abc\}.
\end{equation}
The bound by $3abc$ follows from AM--GM and
$\rho_{11}\rho_{22}\rho_{33}\ge abc$.
For the other bound, first assume the diagonal entries
$d_i=\rho_{ii}$ are positive and put
\[
 A_1=\frac{a^2}{d_1d_2},\quad
 A_2=\frac{b^2}{d_2d_3},\quad
 A_3=\frac{c^2}{d_3d_1}.
\]
These are squared absolute inner products of three unit
vectors. For any distinct $i,j,k$, the Gram constraint
gives
\[
 \sqrt{A_k}\ge
 \left(\sqrt{A_iA_j}-\sqrt{(1-A_i)(1-A_j)}\right)_+
 \ge (2\sqrt{A_iA_j}-1)_+.
\]
Since $2p+(2p-1)_+^2\ge3p^2$ for $0\le p\le1$,
we have $A_1+A_2+A_3\ge3A_iA_j$ for any pair.
Now
\[
 \frac{B_0}{d_1d_2d_3}
 =d_2A_1A_2+d_3A_2A_3+d_1A_3A_1.
\]
This proves \eqref{eq:phasepsd}. Zero diagonal entries
follow by continuity.

In particular, $\E z\ge L/s$ and $\E v\ge R$, so that
\begin{equation}\label{eq:phasefeasible}
       0\le L\le s,\qquad 0\le R\le1,\qquad s\le1/3.
\end{equation}
The last bound also follows from
$2s=\tr\rho^2-\sum_i\rho_{ii}^2\le2/3$.

To complete the proof of \eqref{eq:phasepurlower}, expand
the logarithmic mean in \eqref{eq:phasepurformula}.
The identity
\[
 1-(1-r^2)\frac{\operatorname{arctanh}r}{r}
 =\sum_{k\ge1}\frac{2r^{2k}}{(2k-1)(2k+1)}
\]
gives
\[
 \frac34 W_{\rm p}(\rho)
 =s\,\E\left[
  \frac1{1-z}\sum_{k\ge0}
  \frac{3}{(2k+1)(2k+3)}
  \left(\frac{v}{(1-z)^2}\right)^k\right].
\]
This formula also holds at the endpoints by monotone
convergence. For $k=0$, retain the lower bound
$(1-z)^{-1}\ge1+z+z^2$. For $k=1,2,3$, replace the
denominators involving $1-z$ by one. Discard the remaining
nonnegative terms and apply Jensen's inequality to the
powers of $z$ and $v$. This yields \eqref{eq:phasepurlower}.

\subsection{An upper bound from two successive phase integrations}

For $0\le r\le1/2$, define
\[
 F(r)=\frac1{2\pi}\int_0^{2\pi}
                 (1+2r\cos\theta)\log(1+2r\cos\theta)\,d\theta.
\]
Writing $q=\sqrt{1-4r^2}$, direct integration gives
\begin{equation}\label{eq:phasecircle}
 F(r)=1-q+\log\frac{1+q}{2}.
\end{equation}
For example, factor
$1+2r\cos\theta=\frac{1+q}{2}
 |1+\frac{2r}{1+q}e^{\mathrm i\theta}|^2$
and integrate the Fourier series of the logarithm.
The endpoint follows by continuity.

The power series of $F$ in $r^2$ has nonnegative
coefficients, with leading term $r^2$. This also follows
by integrating the even terms of the series for
$(1+x)\log(1+x)$. Since $F(1/2)=1-\log2$,
\begin{equation}\label{eq:phasecircleupper}
 F(r)\le r^2+\min\{.228r^2,.912r^4\}.
\end{equation}
Indeed $(F(r)-r^2)/r^2$ and $(F(r)-r^2)/r^4$
are nondecreasing on $(0,1/2]$.
We will also use
\begin{equation}\label{eq:phasecircleouter}
 F(r)\le r^2+\frac{2r^4}{(1+q)^2}.
\end{equation}
To obtain the latter, set $v=(1-q)/2$. Then
$r^2=v(1-v)$ and
$F(r)-r^2=v+v^2+\log(1-v)\le v^2/2$.

Choose one of the three edges, denoted by $a$, with
$a<1/2$. For this choice set
\[
 q=\sqrt{1-4a^2},\qquad T=b^2+c^2,\qquad
 U=\frac{T-4u/(1+q)}{q}.
\]
We claim that
\begin{align}
 \mathcal I(\rho)\le U_a
 &:=
 a^2+\frac{2a^4}{(1+q)^2}+U
 +\min\left\{.228U,\frac{.912}{q^5}K_a\right\},
                                           \label{eq:phaseupper}\\
 K_a&=(1+2a^2)T^2-12uT+2q^2b^2c^2+24u^2.
                                           \label{eq:phaseK}
\end{align}
The other two bounds are obtained by permutation.

To prove this, absorb the phases of the matrix entries
into the integration variables. Conditional on the phase
difference along the chosen edge, let
\[
 A=1+2a\cos\theta,\qquad
 Z=b^2+c^2+2bc\cos(\theta+\phi),
 \qquad abc\cos\phi=u.
\]
When one of the amplitudes is zero, use the limiting
interpretation of these formulas. The remaining phase
integration has integrand
$A+2\sqrt Z\cos\psi$ up to a phase translation.
Positivity of $\rho$ implies $2\sqrt Z\le A$.
Consequently
\[
 \mathcal I(\rho)=F(a)+\E_\theta
                       A F(\sqrt Z/A).
\]
Apply \eqref{eq:phasecircleouter} to the first term and
\eqref{eq:phasecircleupper} to the second term.
It remains to evaluate two rational integrals.

We have
\[
 \E_\theta A^{-1}=q^{-1},\qquad
 \E_\theta\frac{\cos\theta}{A}
                  =-\frac{2a}{q(1+q)}.
\]
Hence $\E_\theta Z/A=U$. In particular, the excess over $T$
is
\begin{equation}\label{eq:phaseexcess}
 U-T=\frac{4a^2T-4u}{q(1+q)}.
\end{equation}
For the higher-order term, differentiation of the
reciprocal integral gives
\[
 \E_\theta A^{-3}=\frac{1+2a^2}{q^5},\qquad
 \E_\theta\frac{\cos\theta}{A^3}=-\frac{3a}{q^5},
\]
and
\[
 \E_\theta\frac{\cos^2\theta}{A^3}=\frac{1+8a^2}{2q^5},
 \qquad
 \E_\theta\frac{\sin^2\theta}{A^3}=\frac{q^2}{2q^5}.
\]
The terms odd in $\sin\theta$ vanish. Expansion of $Z^2$
now gives $\E_\theta Z^2/A^3=K_a/q^5$.
This proves \eqref{eq:phaseupper}.

\subsection{The small-amplitude region}

We verify \eqref{eq:phasepuretarget} first for
$0<a\le1/64$, using the largest edge in
\eqref{eq:phaseupper}. Put
\[
 b=av,\qquad c=aw,\qquad u=a^4e,\qquad
 T_0=v^2+w^2,\qquad m=T_0+v^2w^2.
\]
Thus $0\le w\le v\le1$ and $|e|\le vw/a$.
In this subsection all bounds are normalized by subtracting
$s$ and dividing by $a^4$.

Since $q\ge.9995$, the upper bound \eqref{eq:phaseupper},
using its quartic alternative, is at most
\begin{equation}\label{eq:phasesmallupper}
 .51+2.01T_0+1.02T_0^2+1.84v^2w^2
                              -2e+.01(-e)_+.
\end{equation}
Here \eqref{eq:phaseexcess} gives the coefficient $2.01$
of $T_0$. For the quartic term, use
\[
 a^2|e|\le aT_0/2,\qquad
 a^4e^2\le a^2T_0^2/4.
\]
The coefficient of $T_0^2$ is consequently at most
\[
 .912(1+6a+8a^2)/q^5<1.02.
\]
The coefficient of $v^2w^2$ is at most $1.824/q^3<1.84$.

On the other hand \eqref{eq:phasepurlower}, retaining only
$L$ and $sR/5$ beyond the leading term, gives the lower bound
\[
 .8(1+T_0)^2-.6m+3\big(\max\{m,vw/a\}-e\big).
\]
Put $m'=\max\{m,vw/a\}$. Since $e\le m'$,
\[
                    3(m'-e)+2e-.01(-e)_+\ge2m'.
\]
Thus the lower bound minus \eqref{eq:phasesmallupper}
is at least
\begin{equation}\label{eq:phasesmalldiff}
 .29-.01T_0-.22T_0^2-.44v^2w^2+2(m'-m).
\end{equation}
If $vw\le1/16$, then
$T_0\le1+v^2w^2\le1+1/256$, so that
\eqref{eq:phasesmalldiff} is positive.
If $vw>1/16$, then $m'\ge vw/a>4$ and $m\le3$.
Using $T_0\le2$ and $v^2w^2\le1$ again gives strict
positivity. This completes the small-amplitude comparison.

\subsection{A rational certificate on the remaining compact set}

It remains to verify
\begin{equation}\label{eq:phasecertificate}
 \min_{i:\,a_i<1/2}U_{a_i}
 \le s+L+\frac{L^2}s
      +s\left(\frac R5+\frac{3R^2}{35}+\frac{R^3}{21}\right),
\end{equation}
where $(a_1,a_2,a_3)=(a,b,c)$ and $1/64\le a\le1/2$.
We describe the rational interval certificate in detail.

Use the normalized variables
\[
 (a,v,w,e)\in[1/64,1/2]\times[0,1]^2\times[-64,64],
 \qquad b=av,\quad c=aw,\quad u=a^4e.
\]
We impose $w\le v$ and $|e|\le vw/a$ by interval
intersection. Write
\[
 S_0=1+v^2+w^2,\qquad m=v^2+w^2+v^2w^2,
\]
\[
 R_0=4S_0-\frac{3m}{S_0},\qquad
 L_0=3\big(\max\{m,vw/a\}-e\big).
\]
Thus $s=a^2S_0$, $R=a^2R_0$, $L=a^4L_0$.
Useful alternative lower bounds for $R_0$ follow from
\[
 R_0\ge3S_0,\qquad
 R_0=\frac{4(1+v^4+w^4)+5m}{S_0}.
\]
The feasibility tests \eqref{eq:phasefeasible} become
\[
       3a^2S_0\le1,\qquad a^2R_0\le1,\qquad
       a^2L_0\le S_0.
\]

After subtracting $s$ and dividing by $a^4$, the right side
of \eqref{eq:phasecertificate} becomes
\begin{equation}\label{eq:phasecertlow}
 L_0+\frac{a^2L_0^2}{S_0}
 +S_0R_0\left(\frac15+\frac{3a^2R_0}{35}
                         +\frac{a^4R_0^2}{21}\right).
\end{equation}
Every term is nonnegative.

For each choice of edge, let $(h_i,h_j,h_k)$ be a
permutation of $(1,v,w)$, and put
\[
 q_i=\sqrt{1-4a^2h_i^2},\qquad T_i=h_j^2+h_k^2.
\]
The corresponding normalized upper bound is
\begin{align}
 &\frac{2h_i^4}{(1+q_i)^2}
 +\frac{4h_i^2T_i-4e}{q_i(1+q_i)}
 +\min\{A_i,B_i\},                         \label{eq:phasecerthi}\\
 A_i&=\frac{.228}{q_i}
                \left(\frac{T_i}{a^2}-\frac{4e}{1+q_i}\right),
                                                    \nonumber\\
 B_i&=\frac{.912}{q_i^5}
 \left[(1+2a^2h_i^2)T_i^2-12a^2eT_i
             +2q_i^2h_j^2h_k^2+24a^4e^2\right].
                                                    \nonumber
\end{align}
For the last term we also use $a^4e^2\le a^2v^2w^2$.

The certificate evaluates a lower bound for
\eqref{eq:phasecertlow} and an upper bound for
\eqref{eq:phasecerthi} by rational interval arithmetic.
For an interval $[l,h]$ of a square root argument,
the root enclosures are obtained by rounding
$2^{22}\sqrt l$ down and $2^{22}\sqrt h$ down plus one,
then dividing by $2^{22}$.
An edge with lower root bound less than $1/20$ is omitted.
This is legitimate since any one successful upper bound
suffices.

A box is accepted if it is infeasible or if one of the
upper bounds is strictly below the lower bound.
Otherwise bisect a coordinate with largest scaled width,
using scale factors $2,1,1,7/10$ in the displayed variable
order and choosing the first in case of a tie.
The accompanying standard-library Python certificate
terminates after examining $80917$ boxes after the initial
ordering and product constraints, with maximum depth $30$.
It uses no floating-point arithmetic.

\begin{proof}[Proof of Theorem~\ref{th:phaseclassical}]
The small-amplitude comparison and the compact-set
certificate prove \eqref{eq:phasepuretarget}.
The refinement and concavity argument at the beginning
of this section proves \eqref{eq:phaseleak}.

To see optimality, for $0<a<1/2$ take
\[
 \rho_\pm=
 \begin{pmatrix}
 1/2&\pm a&0\\
 \pm a&1/2&0\\
 0&0&0
 \end{pmatrix}.
\]
Use equal probabilities and purify the two states into
orthogonal summands of $B$. Their average active marginal
is diagonal in the displayed basis. The direct sum on $B$
makes the purification deficits add with the same weights.
By \eqref{eq:phasecircle} and \eqref{eq:phasepurformula},
\[
 I=a^2+O(a^4),\qquad W=\frac43a^2+O(a^4).
\]
Hence $I/W\to3/4$.
\end{proof}

\section{A spectral comparison for the phase record}
\label{sec:phasecomparison}

Positive-part integrals for quantum entropy and logarithmic
derivatives occur in \cite{Frenkel,HK,CL,CGLL}. We give the
identities we need and use a truncated resolvent to compare the
spectral laws before and after a measurement. The argument in
this section works in every finite dimension.
Retain the phase measurement and the notation
$\sigma,\nu,\beta,T_e,J,I$ introduced above. In particular,
\[
 \E\proj e=I,\qquad
 \tr T_e=1,\qquad
 T_e=(\bra e\otimes I)\sigma(\ket e\otimes I).
\]
Put
\[
 J_R=J+S(\sigma)-S(\beta)
     =S(\sigma)-\E S(T_e).
\]
Then
\begin{equation}\label{eq:phaserinfo}
                         J_R\ge I.
\end{equation}
Indeed, purify $\sigma$ on a reference system $R$.
Conditional on the phase outcome, the state on $BR$ is pure.
Consequently $J_R=I(Y:R)$, where $Y$ is the phase record.
Every ensemble decomposition of $\sigma$ is obtained by
a measurement on $R$. For example, in the canonical
purification one may use the transpose of
$\sigma^{-1/2}p_z\sigma_z\sigma^{-1/2}$ on the support.
Data processing proves \eqref{eq:phaserinfo}, including
for mixed ensemble members.

\paragraph{The scalar spectral law.}
For a state $X$ and an arbitrary positive semidefinite
matrix $C$ on the same space, let $U_{X,C}$ be the
nonnegative random variable characterized by
\begin{equation}\label{eq:phasehockey}
 H_{X,C}(r):=\tr(X-rC)_+
             =\E(1-rU_{X,C})_+,\qquad r>0.
\end{equation}
To construct its law, consider the convex function
\[
                      q(t)=\tr(tX-C)_+,\qquad t\ge0.
\]
Its right derivative is nondecreasing, takes values in
$[0,1]$, and converges to one. It is therefore the
distribution function of a probability law on $[0,\infty)$,
including a possible atom at zero. Since $q(0)=0$,
integration gives $q(t)=\E(t-U_{X,C})_+$ and hence
\eqref{eq:phasehockey}.

Writing $\Pi_X$ for the support projection of $X$, we have
\begin{equation}\label{eq:phasemean}
 \E U_{X,C}
   =\lim_{t\to\infty}(t-q(t))
   =\tr\Pi_X C\le\tr C.
\end{equation}
For the second equality, use the variational formula
\[
 t-q(t)=\min_{0\preceq P\preceq I}
          \{t(1-\tr PX)+\tr PC\}.
\]
The choice $P=\Pi_X$ gives the upper bound. Every limit
point of minimizing effects as $t\to\infty$ satisfies
$\tr PX=1$, hence $P\succeq\Pi_X$, proving the reverse
bound. Thus no nonsingularity assumption is needed.

Define the increasing concave function
\[
 \Phi(z)=
 \begin{cases}
 z,&0\le z\le1,\\
 1+\log z,&z\ge1.
 \end{cases}
\]
A useful consequence of \eqref{eq:phasehockey} is
\begin{equation}\label{eq:phasephirep}
 \E\Phi(xU_{X,C})
       =\int_0^x\frac{1-H_{X,C}(r)}r\,dr .
\end{equation}
In particular this expectation is nondecreasing in $C$
in the positive semidefinite order. This assertion does
not require the two backgrounds to commute.

\begin{lemma}[Truncated resolvent identity]
\label{lem:phasetruncated}
Let $X=KK^\dagger$ be a state, let $C\succeq0$, and put
\[
 A_s=K^\dagger(C+sI)^{-1}K,\qquad
 M_x(A)=\tr\min(A,xI),
\]
where the minimum is defined by spectral calculus.
Then, for every $x>0$,
\begin{equation}\label{eq:phasetruncated}
 \int_0^\infty
 \left[M_x(A_s)-\frac1{1+s}\right]ds
 =S(X)+1+\log x-\E\Phi(xU_{X,C}).
\end{equation}
\end{lemma}

\begin{proof}
For $r>0$, the nonzero spectrum of $A_s$ agrees with
that of $(C+sI)^{-1/2}X(C+sI)^{-1/2}$.
Congruence and the positive inertia therefore give
\[
 \rank\mathbf1_{\{A_s>r\}}
     =\rank\mathbf1_{\{X-rC>rsI\}}.
\]
Integrating in $s$ gives
\begin{equation}\label{eq:phaseinertia}
 \int_0^\infty\rank\mathbf1_{\{A_s>r\}}\,ds
       =\frac{H_{X,C}(r)}r.
\end{equation}

First take $C=0$. Direct integration of each nonzero
eigenvalue $\lambda$ gives
\[
 \int_0^\infty
 \left[\min(\lambda/s,x)-\frac{\lambda}{1+s}\right]ds
       =\lambda(1+\log x-\log\lambda).
\]
Summation yields \eqref{eq:phasetruncated} in this case.

For general $C$, put $A_s^0=K^\dagger K/s$.
Since $A_s\preceq A_s^0$, the difference of their
eigenvalue counting functions is nonnegative. Thus
Tonelli's theorem and \eqref{eq:phaseinertia} give
\[
 \int_0^\infty[M_x(A_s^0)-M_x(A_s)]\,ds
     =\int_0^x\frac{1-H_{X,C}(r)}r\,dr
     =\E\Phi(xU_{X,C}).
\]
Subtracting proves the identity. All the regularized
integrals converge absolutely. The integrands are bounded
near zero and are $O(s^{-2})$ at infinity.
\end{proof}

\begin{theorem}[Spectral comparison]
\label{th:phasecomparison}
Let $\rho$ be any state on $B$, and suppose
\[
                 0\preceq C\preceq\bar C:=I\otimes\rho .
\]
Write $U_C=U_{\sigma,C}$. Then, for every $x>0$,
\begin{equation}\label{eq:phaseG}
 G_C(x):=J_R+\Phi(x)-\E\Phi(xU_C)\ge0 .
\end{equation}
More precisely, factor $\sigma=KK^\dagger$ and put
\[
 K_e=(\bra e\otimes I)K,\qquad
 A_{e,s}=K_e^\dagger(\rho+sI)^{-1}K_e,\qquad
 U_e=U_{T_e,\rho}.
\]
The following is an exact decomposition into nonnegative
terms.
\begin{align}
 G_C(x)
 ={}&\int_0^\infty
 \left[M_x(\E_e A_{e,s})-\E_e M_x(A_{e,s})\right]ds
 \notag\\
 &+\E_e\left[\Phi(x)-\E_{U_e}\Phi(xU_e)\right]
 \notag\\
 &+\int_0^x\frac{H_{\sigma,C}(r)
                      -H_{\sigma,\bar C}(r)}r\,dr .
 \label{eq:phaseGdecomp}
\end{align}
\end{theorem}

\begin{proof}
The completeness relation of the measurement gives
\[
 \E_e A_{e,s}=K^\dagger(\bar C+sI)^{-1}K.
\]
Apply Lemma~\ref{lem:phasetruncated} to this matrix
and separately to each $A_{e,s}$. Subtraction yields
\begin{align*}
 &\int_0^\infty
 \left[M_x(\E_e A_{e,s})-\E_e M_x(A_{e,s})\right]ds\\
 &\qquad=J_R-\E\Phi(xU_{\bar C})
                     +\E_e\E_{U_e}\Phi(xU_e).
\end{align*}
The interchange of expectation and integration is valid
by the uniform bounds in the proof of the lemma, since
all $T_e$ are states and the matrix dimensions are fixed.
Equation~\eqref{eq:phasephirep} now proves
\eqref{eq:phaseGdecomp}.

For the first term, $M_x(A)=\tr A-\tr(A-xI)_+$ is
concave. For the second term, \eqref{eq:phasemean}
gives $\E U_e\le\tr\rho=1$, so scalar Jensen and
monotonicity apply. The last term is nonnegative by
$C\preceq\bar C$.
\end{proof}

\paragraph{The entropy increment.}
For $u,y\ge0$ put
\[
 b(u,y)=(u+y)\log(u+y)-u\log u-y\log y
\]
with the usual convention at zero. For any state $X$
and any $C\succeq0$,
\begin{equation}\label{eq:phaseentropyinc}
 S_{\un}(C+yX)-S_{\un}(C)
   =yS(X)-y\log y-\E b(U_{X,C},y).
\end{equation}
Here is a direct verification. With $A_s$ as in
Lemma~\ref{lem:phasetruncated}, scalar spectral integration
and the determinant identity give
\[
 S_{\un}(C+yX)-S_{\un}(C)
 =\int_0^\infty
   \left[\log\det(I+yA_s)-\frac y{1+s}\right]ds-y.
\]
Subtract the expression for general $C$ from that for
$C=0$. Using \eqref{eq:phaseinertia}, the difference is
\[
 \int_0^\infty
 \frac{y}{1+yr}\frac{1-H_{X,C}(r)}r\,dr
 =\E\int_0^\infty
 \frac{y\min(1,rU_{X,C})}{r(1+yr)}\,dr
 =\E b(U_{X,C},y).
\]
The last equality follows by splitting the integral at
$r=1/U_{X,C}$, with value zero if $U_{X,C}=0$.
This proves \eqref{eq:phaseentropyinc}.

Now let $D=1/\|\tau\|_\infty$, $C=D\tau\otimes\rho$
and $y=Dt/(1-t)$, where $0<t<1$. Use the local
quantities $g$ and $H(t)$ above and define
\[
 f_C(y)=y\left[\frac{g-H(t)}t+J\right].
\]
The aligned increment on a top eigenvector uses the
scalar background $D\|\tau\|_\infty=1$. Consequently,
scaling \eqref{eq:phaseentropyinc} gives exactly
\begin{equation}\label{eq:phasef}
 f_C(y)=yJ_R+b(1,y)-\E b(U_C,y).
\end{equation}
In particular $f_C(0)=0$ by continuous extension and
\begin{equation}\label{eq:phasefprime}
 f_C'(v)=J_R+\log(1+1/v)-\E\log(1+U_C/v).
\end{equation}

\begin{corollary}[Positive integral representation]
\label{cor:phasekernel}
For every $v,y>0$,
\begin{align}
 f_C'(v)&=\int_0^\infty
               \frac{2v}{(1+vx)^3}G_C(x)\,dx,
                 \label{eq:phasekernelprime}\\
 f_C(y)&=\int_0^\infty
               \frac{y^2}{(1+yx)^2}G_C(x)\,dx .
                 \label{eq:phasekernel}
\end{align}
In particular $f_C$ is nonnegative and nondecreasing.
\end{corollary}

\begin{proof}
For $u\ge0$ and $v>0$ the scalar identity
\[
 \log(1+u/v)=\int_0^\infty
                 \frac{2v}{(1+vx)^3}\Phi(xu)\,dx
\]
follows by differentiation in $u$ and evaluation at zero.
Indeed, the derivative on the right equals
\[
 \int_0^\infty\frac{2v}{(1+vx)^3}
                       \min(x,1/u)\,dx
       =\int_0^{1/u}\frac{ds}{(1+vs)^2}
       =\frac1{u+v}.
\]
The kernel has integral one. Apply this formula to
\eqref{eq:phasefprime} to obtain
\eqref{eq:phasekernelprime}. Integrating from zero to
$y$ and using Tonelli's theorem proves
\eqref{eq:phasekernel}.
\end{proof}

\paragraph{A second lower bound from the optimized tangent.}
Let $B_0=I\otimes\beta$ and extend
$\mathcal L_{B_0}(\sigma)$ by zero off $\supp B_0$. Put
\[
 \kappa=\tr\sigma\mathcal L_{B_0}(\sigma)=1+V-W,
 \qquad
 a_C=\tr C\mathcal L_{B_0}(\sigma).
\]
Positivity and the background bound imply
\[
 0\le a_C\le
 \tr(I\otimes\rho)\mathcal L_{B_0}(\sigma)
 =\tr\rho\,\Pi_\beta\le1.
\]
For every $v>0$ we have
\begin{equation}\label{eq:phaseoptimized}
 f_C'(v)\ge J+\log\frac{1+v}{a_C+v\kappa}
 \ge J-\log\left(1+\frac v{1+v}(V-W)\right).
\end{equation}

Indeed, differentiating the entropy increment directly
gives
\[
 f_C'(v)=J-S(\beta)+\log(1+v)
                           -\tr\sigma\log(C+v\sigma).
\]
For $M=C+v\sigma$ use the logarithm tangent at $cB_0$,
where $c>0$. This gives
\[
 \tr\sigma\log M
 \le -S(\beta)+\log c-1+\frac{a_C+v\kappa}{c}.
\]
Choosing $c=a_C+v\kappa$ proves
\eqref{eq:phaseoptimized}.

For completeness, the tangent is valid without a
faithfulness assumption. Put $H=M-cB_0$ and
$R_s=(cB_0+sI)^{-1}$. The resolvent identity gives
\begin{align*}
 \tr\sigma\log M
 ={}&\tr\sigma\log(cB_0)
       +\tr H\mathcal L_{cB_0}(\sigma)\\
 &-\int_0^\infty
       \|(M+sI)^{-1/2}H R_s\sqrt\sigma\|_2^2\,ds.
\end{align*}
The logarithms are paired only against $\sigma$, whose
support is contained in both supports. The formula follows
first on truncated integration intervals and then by
taking the endpoints to zero and infinity.

\section{The local inequality for all posterior probabilities}
\label{sec:allposterior}

We now prove Lemma~\ref{lem:removal}. Write
\[
 B_u(y)=b(u,y),\qquad X_0=43/20,\qquad
 \gamma=\gamma_{D,x},\qquad \alpha=1-\gamma.
\]
For $0<t<1$, set $y=Dt/(1-t)$. Multiplying the desired
comparison by $D+y$ shows that it is equivalent to
\begin{equation}\label{eq:curvegoal}
 f_C(y)-\alpha yI+R_{D,x}(y)\ge0,\qquad
 R_{D,x}(y)= B_1(x)+\gamma[B_D(y)-B_D(x)]-B_1(y).
\end{equation}
Here $f_C$ is defined using the record actually chosen.
All terminating decimals below are rationals. The same
argument works for $d<3$ by padding with zero eigenvalues.

\subsection{The scalar remainder}

Let $L_D(y)=\log(1+D/y)$. For $D>1$ the ratio
$L_1(y)/L_D(y)$ is strictly decreasing in $y$. For example,
$\log(1+r z)/\log(1+z)$ for $0<r\le1$ equals
\begin{equation}\label{eq:curveratio}
 \int_0^1\frac{r(1+z)^s}{1-r+r(1+z)^s}\,ds,
\end{equation}
which is increasing and concave in $z\ge0$ and strictly
increasing if $r<1$. Take $r=1/D$ and $z=D/y$.
Now
\[
 \partial_y R_{D,x}(y)=\gamma L_D(y)-L_1(y).
\]
Consequently $R_{D,x}$ decreases up to $x$, increases
after $x$, and has a unique finite zero at $x$. For
$D=1$ it vanishes identically. For $y\ge X_0$ we can
set $x=X_0$ in \eqref{eq:curvegoal}, since $\alpha$ is
nondecreasing in $x$ and
\[
 \partial_x R_{D,x}(y)
   =(\partial_x\gamma_{D,x})[B_D(y)-B_D(x)]\le0
                          \quad(0<x\le X_0).
\]

For fixed $y\ge X_0$, $R_{D,X_0}(y)$ is increasing and
concave in $D$. Indeed, for $X_0\le v\le y$ use
\eqref{eq:curveratio} with $r=X_0/v$ and $z=D/X_0$
in $L_D(v)/L_D(X_0)$. Multiply by $L_1(X_0)$, subtract
$L_1(v)$ and integrate from $X_0$ to $y$. In particular,
\begin{equation}\label{eq:curveconcave}
 R_{D,X_0}(y)\ge\frac{D-1}{2}R_{3,X_0}(y).
\end{equation}

\subsection{Small posteriors and the choice of record}

The second inequality of \eqref{eq:phaseoptimized}, with
$\log(1+w)\le w$ and integrated from zero, gives
\begin{equation}\label{eq:curvetan}
 \frac{g-H(t)}t\ge\Lambda(y)(W-V),\qquad
 \Lambda(y)=1-\frac{\log(1+y)}y.
\end{equation}
If $V<W$, the constant record therefore proves a strict
inequality for every $y>0$. If $V=W=0$, the same tangent gives $g\ge H(t)$. Write
$A_i=\sigma_{ii}$. Since
\[
 W=\sum_{i\ne j}\tr A_i\mathcal L_\beta(A_j)
   =\sum_{i\ne j}\int_0^\infty
    \|\sqrt{A_i}(\beta+sI)^{-1}\sqrt{A_j}\|_2^2\,ds,
\]
the supports of the $A_i$ are pairwise orthogonal. Indeed
each integrand vanishes, and multiplying it by $s^2$ and
letting $s\to\infty$ gives $\tr A_iA_j=0$. Measure $A$
in the eigenbasis used to define $V,W$. Its outcome $Y$
is recoverable from $B$, so $J=H(Y)=S(\nu)$ and
$I\le H(Y)$. The gain $J-\alpha I$ is at least
$\gamma S(\nu)$. Thus for equality $\nu$ must be pure,
and the record is then deterministic.

For pure $\nu=[v]$ every active state factors there.
The identity
\[
 g=S((1-t)\tau+t[v])+I(X_1:B)-I(A:B)
\]
uses the classical activity indicator $X_1$ and the
two product states conditioned on it. The information
difference is nonnegative by data processing. The first
term is at least $H(t)$ by eigenvalue majorization for
a sum. Equality requires $v$ to be a top eigenvector,
since equality of entropies forces equality of spectra,
hence also equality of the traces of the squares.
In this case $A$ is classical in a common eigenbasis and
the information difference is $I(X_1:B\mid A)$.
At the outcome $v$ both branches have positive weight,
so equality requires $\rho=\beta$. For $D>1$ the
scalar remainder also forces $y=x$.

In the remaining cases $V\ge W$ and $V>0$. Take the
phase record. With
\[
 c=.459,\qquad a_0=.612,\qquad r_0=2.07
\]
we have $J\ge cV$ by Theorem~\ref{th:phasequantum} and
$cW\ge a_0 I$ by Theorem~\ref{th:phaseclassical}. Since
$\Lambda$ is increasing and $\Lambda(r_0)<c$,
\[
 f_C(y)/y\ge cW+(c-\Lambda(y))(V-W)
                              \qquad(0<y\le r_0).
\]
In particular the right side is positive. The monotonicity
in Corollary~\ref{cor:phasekernel} implies
\begin{equation}\label{eq:curvesmall}
 f_C(y)>0,\qquad f_C(y)\ge a_0\min(y,r_0)I
                                      \quad(y>0).
\end{equation}
As $\gamma_{D,x}$ decreases in $D$ and $x$, we obtain
strict inequality in \eqref{eq:curvegoal} in both ranges
\[
 \begin{array}{cc}
 D\le3,& y\le2.25,\\
 D\le1.3,& y\le6 .
 \end{array}
\]
Indeed $(1-\gamma_{3,X_0})2.25<a_0r_0$ and
$(1-\gamma_{1.3,X_0})6<a_0r_0$. The case $D=1$ is
immediate for all $y$.

\subsection{The tail}

For $D>1$, concavity of $\Phi$ and $0\le\Phi'\le1$, together with $\E U_C\le D$, give
\[
 G_C(s)\ge[J_R-(D-1)s]_+ .
\]
Integrate this bound against $y^2/(1+sy)^2$. Using
$I\le J_R$ and $z=yJ_R/(D-1)$ gives
\begin{align*}
 f_C(y)-\alpha yI
 &\ge (D-1)[\gamma z-\log(1+z)]\\
 &\ge -(D-1)(\gamma-1-\log\gamma).
\end{align*}
The quantity $\gamma-1-\log\gamma$ decreases with $\gamma$ on $(0,1]$.
By \eqref{eq:curveconcave} and monotonicity in $y\ge X_0$,
the following two comparisons suffice for $y\ge6$ when
$D\le1.3$ and for $y\ge48$ when $D\le3$, respectively:
\[
 \tfrac12 R_{3,X_0}(Y)>\gamma_{d,X_0}-1-\log\gamma_{d,X_0},
 \qquad (d,Y)=(1.3,6),\ (3,48).
\]

\subsection{The middle interval}

It remains to prove strict positivity on
$1.3\le D\le3$, $2.25\le y\le48$ at $x=X_0$.
Two tests on the same scalar law $U=U_C$ will suffice.
For $v>0$, write $z=v/(1+v)$ and
$\delta(v)=\log(z/c)-1+c/z$. Equations
\eqref{eq:phasefprime} and \eqref{eq:phaseoptimized} yield
\begin{equation}\label{eq:curvelog}
 \E\log\frac{U+v}{1+v}\le J_R-a_0 I+\delta(v).
\end{equation}
Indeed $J\ge c(V-W)+a_0 I$ and the minimum of
$cb-\log(1+zb)$ for $b>-1/z$ equals $-\delta(v)$.
The second test, from \eqref{eq:phaseG}, is
\begin{equation}\label{eq:curvephi}
 \E[\Phi(U/w)-1/w]\le J_R\qquad(w\ge1).
\end{equation}

Set
\[
 A_D(y)=B_1(X_0)+\gamma_{D,X_0}[B_D(y)-B_D(X_0)].
\]
For a fixed $y$ take numbers $h,p,q\ge0$, $v>0$, $w\ge1$
such that
\begin{equation}\label{eq:curvebudget}
 p+q\le y,\qquad (1-a_0)p+q\le \gamma_{3,X_0}y .
\end{equation}
Define
\begin{align}
 P_D(u)={}& A_D(y)-B_u(y)+h(u-D)\notag\\
 &+p\left[\log\frac{u+v}{1+v}-\delta(v)\right]
              +q[\Phi(u/w)-1/w].\label{eq:curveP}
\end{align}
Then the quantity in \eqref{eq:curvegoal} is at least
$\E P_D(U)$. Indeed, the last three contributions beyond
$A_D(y)-B_U(y)$ have total expectation at most
\[
 (p+q)J_R-a_0pI
 \le y(J_R-I)+\gamma_{D,X_0}yI,
\]
by $\E U\le D$, \eqref{eq:curvelog}, \eqref{eq:curvephi},
$J_R\ge I$ and \eqref{eq:curvebudget}.

\paragraph{A finite certificate.}
The $33$ rows of \texttt{check\_curve.py} give
$(y,h,p,v,q,w)$ as exact decimals. The following checks
certify the whole continuum. If a function has second
derivative at most $K$ on an interval of length $b$, its
value is at least its chord minus $Kb^2/8$, by concavity
after subtracting a quadratic. This also applies across
finitely many joins with continuous first derivative.

First, hold the states and the phase measurement fixed.
As a function of $y$, the left side of \eqref{eq:curvegoal}
has second derivative
\[
 \E\frac{U}{y(y+U)}-\frac{\gamma_{D,X_0}D}{y(y+D)}
 \le\frac{(1-\gamma_{D,X_0})D}{y(y+D)}
 \le\frac{1.69}{y(y+3)} .
\]
Here we used Jensen's inequality and
$3(1-\gamma_{3,X_0})<1.69$. Assign to each row the larger
of the two adjacent chord errors
$1.69(b-l)^2/[8l(l+3)]$, with $[l,b]$ the corresponding
interval between rows. At an endpoint use its only adjacent
interval. This comparison interpolates the original
entropy expression. No continuity of the witnesses from
one row to the next is needed.

For each row verify \eqref{eq:curvebudget} and check that
$P_D(u)$ strictly exceeds the assigned error for every
$u\ge0$. Only $D=1.3,3$ need be checked, by the concavity
in $D$ of $A_D(y)-hD$. On $[0,2^{-16}]$ evaluate $-B_u(y)$
at the right endpoint and the increasing terms at zero.
For $u\ge2^{34}$ the derivative is at least $h-y/2^{34}>0$.
On each intervening interval $[l,b]$ we have
\[
 P_D''(u)\le\frac{y}{l(l+y)} ,
\]
since the logarithm and $\Phi$ are concave. Use the chord
test and bisect whenever the test is inconclusive. The
certificate visits $5621$ interval nodes in total.

All checks use integer arithmetic with outward rounding
at scale $10^{22}$. To evaluate a logarithm, reduce its
argument to $2^jv$ with $1\le v\le2$. For $z=(v-1)/(v+1)$
use
\[
 \log v=2\sum_{k=0}^{23}\frac{z^{2k+1}}{2k+1}+\epsilon,
 \quad 0\le\epsilon\le\frac{2z^{49}}{49(1-z^2)}<10^{-22},
\]
also for $\log2$. This proves \eqref{eq:curvegoal} on the
remaining rectangle and completes the interior case of
Lemma~\ref{lem:removal}.

\paragraph{AI assistance.}
AI systems contributed substantially to the mathematical arguments,
proof checks and writing of this paper. The claims await independent
human review.

\paragraph{Finite checks.}
The proofs of Theorem~\ref{th:phaseclassical}
and Lemma~\ref{lem:removal} include finite calculations.
Run \texttt{python -B check\_phase.py} and
\texttt{python -B check\_curve.py} with standard Python
and assertions enabled. No optimizer, external data or
third-party libraries are required. The programs check
the indicated inequalities only. The matrix arguments
and the reduction to those inequalities are written proofs.

\end{document}